\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,longtable,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Hyperbolic Coxeter Realizations of Chiseled Secondary Polytopes},pdfauthor={Adam Guetz}}
\newcommand{\R}{\mathbb R}
\newcommand{\Hy}{\mathbb H^3}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Hyperbolic Coxeter Realizations of\\Chiseled Secondary Polytopes}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID
\href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628};
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{December 15, 2026}
\begin{document}
\maketitle
\begin{abstract}
The chiseled secondary polytope of a point configuration has the maximal nestings of regular subdivisions of the configuration as its vertices. Assign the dihedral angle $\pi/2$
to every edge with an endpoint on four facets, and $\pi/3$ to every other edge. For $k+4$ points in general affine
position in $\R^k$ whose nested poset is the face lattice of a $3$-polytope, we verify Andreev's conditions for this
rule directly from the combinatorics of the subdivisions, using the companion paper's description of these
polytopes, so it is realized by a finite-volume hyperbolic Coxeter
polyhedron, unique up to isometry. Billiard trajectories in this polyhedron that avoid the edges unfold into
geodesics of a reflection tiling. For the five three-dimensional models of the companion paper the realizations are
also isolated by interval certificates, which accompany the paper. The five reflection groups have growth rates
between 42 and 128 that are neither Salem nor Pisot numbers, their covolumes are enclosed to within $6\cdot10^{-31}$,
and none is arithmetic. In dimension four, two chiseled polytopes admit no hyperbolic Coxeter realization. In every
corank, the affine dependencies of the cells of every regular subdivision are independent as soon as this holds on
the facets of the secondary polytope; we outline what happens beyond that condition.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $A$ be $k+4$ points in general affine position spanning $\R^k$ whose whole recursive-family poset,
the poset of nested regular subdivisions of $A$, is the face poset of a $3$-polytope; this polytope is
a chiseled secondary polytope in the sense of the companion paper \cite{csp}. Assign to each edge $e$
of it the dihedral angle
\begin{equation}\label{eq:rule}
 \theta_e=\begin{cases}\pi/2,&\text{an endpoint of $e$ lies on four facets},\\
 \pi/3,&\text{otherwise}.\end{cases}
\end{equation}
We show that this angle rule satisfies Andreev's conditions, so that it is realized by a finite-volume
hyperbolic Coxeter polyhedron, unique up to isometry (Theorem~\ref{thm:anglerule}). The same rule
supplies labels 2 and 3 for the unlabelled edges in a worked example of Atkinson
\cite[Figure~16]{atkinson11}; that example also has edges with other explicit labels.

The chiseled secondary polytopes of the companion paper \cite{csp} have the maximal nestings of regular subdivisions of a point configuration as their vertices. (The word \emph{chiseled} comes from Ardila-Mantilla, Arkani-Hamed, Figueiredo
and Vaz\~ao \cite{combinatorics}, who obtain the cosmohedron by chiseling a polytope at each vertex; the companion
paper explains how the usage here differs.) This paper asks when the face lattice of such a polytope is that of a finite-volume hyperbolic Coxeter polyhedron,
whose billiard trajectories avoiding the edges unfold into geodesics of a tiling of $\Hy$.

The main results are these.
\begin{itemize}
\item The angle rule satisfies Andreev's conditions for every configuration of $k+4$ points in general affine
 position whose nested poset is a $3$-polytope (Theorem~\ref{thm:anglerule}); the realizations are unique up to
 isometry, also by rigidity (Theorem~\ref{thm:rigidity}).
\item In dimension four the rule has no analogue: moment $n=8$ and the chiseled $P(3,6)$ admit no
 hyperbolic Coxeter realization (Proposition~\ref{prop:obstruction}).
\item For the five three-dimensional models of \cite{csp}, the angle rule~\eqref{eq:rule} is realized by a
 finite-volume hyperbolic Coxeter polyhedron, isolated by an interval certificate (Theorem~\ref{thm:existence}).
\item The five reflection groups have quintic growth denominators, with growth rates between 42 and 128 that are
 neither Salem nor Pisot numbers (Theorem~\ref{thm:growth}); their covolumes are enclosed to within
 $6\cdot10^{-31}$ (Theorem~\ref{thm:covolume}); none is arithmetic (Theorem~\ref{thm:nonarith}).
\item In every corank, every regular subdivision has zero excess as soon as every facet subdivision does
 (Proposition~\ref{prop:excess}), and under zero excess four readings of the nested order agree
 (Proposition~\ref{prop:readings}).
\end{itemize}
Results beyond zero excess or general position are supported only by outlines and exact computations; they are
marked \emph{outline only}.

Section~\ref{sec:setting} recalls what is used from the companion paper, including its flag-contraction
description of these polytopes, and treats excess. Section~\ref{sec:coxeter} proves the angle rule,
contrasts the two four-dimensional obstructions, and treats the five models, their reflection groups and
the billiards. Section~\ref{sec:data} says which computations ship with the paper, and
Section~\ref{sec:open} collects the outline-only results and open questions.
Appendix~\ref{app:certificates} describes the certificates.

Exact computations, finite certificates, numerical comparisons and written arguments are kept apart throughout.
Theorems of Andreev, Vinberg, Steinberg, Mostow and Prasad are used in the forms stated by the cited sources.

\section{What is used from the chiseled paper}\label{sec:setting}
The objects are those of the companion paper \cite{csp}, and twelve of its results are used as stated there. For a
marked point configuration, a \emph{regular Matryoshka} recursively chooses a regular covering subdivision of a
marked full-dimensional cell or stops; families are deduplicated, and the face order is reverse inclusion with an
added empty face \cite[Definition~2.1]{csp}. The secondary polytope has the regular marked subdivisions as its
nonempty faces \cite[Section~2]{csp}, recalled there from GKZ. The seven models used, with their face vectors from \cite[Table~2]{csp}, are the
hexagon $(72,114,44)$; moment, sphere and interior $n=7$, $(120,198,80)$, $(120,198,80)$ and $(128,214,88)$;
$C(8,4)$, $(184,312,130)$; and, in dimension four, moment $n=8$, $(1680,3936,2960,704)$, and the chiseled $P(3,6)$
polytope, $(800,1740,1168,228)$.

For $k+4$ points spanning $\R^k$ in general affine position whose whole recursive-family poset is the face poset of
a $3$-polytope, \cite[Section~9]{csp} describes that polytope as a flag truncation of the secondary polytope with
some edges contracted (recalled before Theorem~\ref{thm:anglerule}), and verifies the description on three planar
configurations with interior points. The contraction theorem used for the existence certificates is also recalled
there. These twelve results have not yet been externally reviewed.

\paragraph{Excess.}
Let $A$ be $n$ points affinely spanning $\R^k$, so that its secondary polytope has dimension $d=n-k-1$, the
corank of $A$. Only the maximal cells of a regular marked subdivision $S$ are used, and a cell carries every point
on its lower face, used or not. For a cell $C$ let $\Lambda(C)\subseteq\R^n$ be the space of affine dependencies
among the points of $C$, and put
\[
 t(S)=\sum_C\dim\Lambda(C),\qquad e(S)=t(S)-\dim\Big(\sum_C\Lambda(C)\Big).
\]
The \emph{excess} $e(S)$ is zero exactly when the spaces $\Lambda(C)$ form a direct sum. The heights that are
affine on every cell of $S$ form the orthogonal complement of $\sum_C\Lambda(C)$, which is the linear span of the
normal cone of the face of the secondary polytope corresponding to $S$; so that face has dimension
$\dim\sum_C\Lambda(C)=t(S)-e(S)$. Say that $A$ satisfies $T_d$ if every proper regular subdivision has
$t(S)\le d-1$.

\begin{proposition}\label{prop:excess}
For every $A$, in every corank and with no general-position assumption, the following are equivalent: every
regular subdivision has zero excess; every subdivision corresponding to a facet of the secondary polytope has zero
excess; $A$ satisfies $T_d$.
\end{proposition}
\begin{proof}
If every subdivision has zero excess, a proper subdivision $S$ has $t(S)$ equal to the dimension of its face, at
most $d-1$. Under $T_d$, a facet subdivision has $d-1=\dim\sum_C\Lambda(C)\le t(S)\le d-1$, so its excess is zero.
Conversely, suppose a proper subdivision $R$ has positive excess, and choose a relation $\sum_C\lambda_C=0$ with
$\lambda_C\in\Lambda(C)$ whose set $I$ of nonzero terms is minimal; $I$ has at least two cells. Let $S$ be any facet
subdivision whose face contains that of $R$. Each cell of $R$ lies in exactly one cell of $S$; grouping the relation
by these cells gives one vector in each dependency space of $S$, and as $S$ has zero excess each group sums to zero.
By minimality all cells of $I$ lie in one cell of $S$, so a height inducing $S$ is affine on their union $U$. The
normal cone of the face of $R$ is spanned by the normals of the facets containing it, so a height inducing $R$ is
also affine on $U$. Each cell of $I$ is full-dimensional, so its lower supporting hyperplane is the graph of that
one affine function, and two distinct maximal cells of $R$ would share it, which is impossible.
\end{proof}

\paragraph{Four readings of the nested order.}
The recursive-family order recalled above refines each cell independently; call this reading V. Three narrower
readings are also in use: F keeps the families whose final cells meet face to face, with the same points on every
common face; D2 keeps those whose independently stopped sections meet in this way; and D3 those whose sections
are, in addition, regular subdivisions of $A$. A \emph{section} of a family is a covering by cells obtained by
stopping each branch of the recursion somewhere.

\begin{proposition}\label{prop:readings}
\textup{(a)} If every regular subdivision of $A$ has zero excess, every section of every V family is a regular
subdivision of $A$, and the four readings give the same order.
\textup{(b)} If some regular subdivision $S$ of $A$ has excess $e>0$, the V order has a chain of $d+e$ strict
inclusions among nonempty families, too long for the face lattice of a $d$-polytope.
\end{proposition}
\begin{proof}
First a gluing step. Let $S$ be a regular subdivision with zero excess, and for each cell $C$ of $S$ let $R_C$ be a
regular subdivision of $C$, possibly trivial. Heights on $C$ modulo affine functions form the dual of $\Lambda(C)$,
and the restriction map $\R^A\to\bigoplus_C\R^C/\mathrm{Aff}(C)$ is dual to the sum map
$\bigoplus_C\Lambda(C)\to\R^A$. Zero excess makes the sum map injective, so the restriction map is onto, and some
$g\in\R^A$ induces $R_C$ on every cell $C$ at once. If $\omega$ induces $S$, then for small $\varepsilon>0$ the height
$\omega+\varepsilon g$ induces the subdivision whose cells in $C$ are those of $R_C$, a standard fact. So the union of
the $R_C$ is a regular subdivision of $A$.

(a) A section is reached from $\{A\}$ by replacing one cell at a time by the cells of a regular subdivision of that
cell. By induction, using the gluing step with trivial refinements on the other cells, each section is a regular
subdivision of $A$, and so has zero excess by hypothesis. Cells of a regular subdivision meet face to face, each
carrying the points of $A$ on its lower face, so every V family satisfies the conditions of F, D2 and D3. As these
readings keep subsets of the V families with the same order, the four agree.

(b) The face of $S$ has dimension $m=t(S)-e$. Choose faces $Q_{d-1}\supset Q_{d-2}\supset\dots\supset Q_m$ of the
secondary polytope, of the indicated dimensions, with $Q_m$ the face of $S$, and let $S_j$ be the subdivision of
$Q_j$. The families $\{A\}\cup S_{d-1}\cup\dots\cup S_j$, for $j=d-1,\dots,m$, are V families (each cell of $S_{j+1}$ is
refined by the restriction of $S_j$, a regular subdivision of that cell), and give $d-m$ strict inclusions after
$\{A\}$. Then refine the cells $C$ of $S$ one step at a time along a maximal flag of faces of the secondary polytope
of $C$, which has dimension $\dim\Lambda(C)$; this adds $\sum_C\dim\Lambda(C)=t(S)$ strict inclusions. Every new cell is a proper marked subset of an earlier cell and was absent from the previous family, so each inclusion is strict, and the chain has $d-m+t(S)=d+e$ of them. A chain
of nonempty faces of a $d$-polytope has at most $d$ strict inclusions.
\end{proof}

\begin{corollary}\label{cor:zeroexcess}
Every configuration in the setting of \cite[Section~9]{csp}, whose whole recursive-family poset is a $3$-polytope,
has zero excess. The results of Section~\ref{sec:coxeter} therefore hold under each of the four readings.
\end{corollary}

\section{Hyperbolic Coxeter realizations and billiards}\label{sec:coxeter}
This section proves that the angle rule~\eqref{eq:rule} satisfies Andreev's conditions in the setting
of the introduction, shows that the realizations are unique, contrasts the two four-dimensional
obstructions, and then treats the five models, their reflection groups and the billiards.
\paragraph{Andreev's conditions.}
We use Andreev's theorem for finite-volume non-obtuse polyhedra \cite{andreev2} in the form stated by Kolpakov
\cite[Theorem~4]{kolpakov}, with conditions (m0)--(m5); Kolpakov states it after the survey of Vinberg and
Shvartsman \cite{vs}. For a polyhedron other than a simplex with three or four facets at every vertex, angles in $(0,\pi/2]$ are realized
exactly when trivalent vertex sums are at least $\pi$, four-valent sums equal $2\pi$, prismatic 3- and 4-circuits
have sums below $\pi$ and $2\pi$, two facets meeting only at an ideal vertex, with a third facet adjacent to both and
not through it, have angle sum below $\pi$, and a triangular-prism clause holds. Kolpakov's prismatic circuit is a
cycle of facets, each adjacent only to its two neighbours, no three through a common vertex; the checks below use the
larger set of \cite{rhd}, whose crossed edges have pairwise distinct endpoints, which is conservative.

\paragraph{The angle rule in general.}
The five models are instances of one argument. Let $A$ be $k+4$ points spanning $\R^k$ in general affine position
whose whole recursive-family poset is the face poset of a $3$-polytope. By \cite[Section~9]{csp}, the polytope is
then the flag truncation of the secondary polytope with, for each \emph{marked square} $f$ (a square face whose
subdivision has two corank-one cells) and each vertex $v$ of $f$, the edge between the two flags through $v$ and $f$
contracted; its facets are the cuts of the proper regular subdivisions.

\begin{theorem}\label{thm:anglerule}
In this setting the angle rule~\eqref{eq:rule} satisfies Andreev's conditions, so it is realized by a finite-volume
hyperbolic Coxeter polyhedron, unique up to isometry.
\end{theorem}
\begin{proof}
The polyhedron is neither a simplex nor a triangular prism, so the simplex exception and the triangular-prism clause
of Andreev's theorem do not arise. Indeed, the secondary polytope is three-dimensional, so it has at least four
vertices, six edges and four $2$-faces; each of these at least fourteen proper nonempty faces is a proper regular
subdivision, whose cut is a facet, while a simplex has four facets and a triangular prism five.
The vertices are finite with angles $\pi/2,\pi/3,\pi/3$, ideal and trivalent with three angles $\pi/3$, or ideal and
four-valent with four right angles. Two distinct vertices, edges or faces of the secondary polytope are never
comparable in refinement order, so cuts of the same source dimension are never adjacent, and the dual graph is
tripartite in vertex, edge and face cuts. There are no prismatic 3-circuits: three mutually adjacent cuts of a
vertex $v$, an edge $e$ and a face $f$ force $v\subset e\subset f$, so they share the vertex of the flag $(v,e,f)$.
A 4-circuit whose cuts alternate between two of the three kinds, other than vertex and face cuts, would need two
vertices on two common edges or two faces sharing two edges; a 4-circuit using all three kinds has three of its
cuts through one vertex. So a prismatic 4-circuit consists of the cuts of two vertices $v,v'$ and two faces $f,f'$
with $f\cap f'$ the edge $vv'$. Both faces are unmarked, because the cut of a marked square is not adjacent to any
vertex cut, and the four crossed edges have trivalent endpoints, so they carry four angles $\pi/3$. Condition (m5)
has no instance: at a four-valent vertex $(v,f)$ the non-adjacent pairs are the cuts of $v$ and $f$ and the cuts of
the two edges of $f$ at $v$, and a cut adjacent to both members of either pair passes through that vertex.
Andreev's theorem gives a finite-volume realization, unique up to isometry; Theorem~\ref{thm:rigidity} gives
uniqueness a second way, since each cut has a non-adjacent cut of its own kind.
\end{proof}
Interval certificates as in Theorem~\ref{thm:existence} also realize the angle rule on the three planar
configurations with interior points of \cite[Section~9]{csp}: the pentagon with one interior point, the
quadrilateral with two and the triangle with three.

A finite-volume hyperbolic Coxeter polyhedron is a fundamental domain for the discrete group generated by the
reflections in its facets, with the Coxeter presentation read off from its labelled face lattice
\cite{vinberg85}; we use this reflection-group theorem in the form stated in \cite{nk,yukita}. (The general
Poincar\'e polyhedron theorem in the form of \cite{ag} sets ideal cycles aside and is not the result used.)

\paragraph{Uniqueness.}
Uniqueness up to isometry for prescribed non-obtuse combinatorics and angles is part of Andreev's theorems
\cite{andreev1,andreev2}; for finite-volume polyhedra with more than four vertices it is stated in Atkinson's
restatement \cite[Theorem~2.1]{atkinson11}, where a realization preserves the labelled combinatorics, as here (see
also \cite{rhd} for compact and \cite{atkinson} for equiangular polyhedra). For the polyhedra of this paper rigidity
gives a second route.

\begin{theorem}\label{thm:rigidity}
Let $P_1,P_2\subset\Hy$ be finite-volume Coxeter polyhedra in which every facet has a non-adjacent facet, and let
$\varphi$ be an isomorphism of their face lattices preserving the dihedral angles. Then an isometry of $\Hy$
carries $P_1$ to $P_2$ and induces $\varphi$.
\end{theorem}
\begin{proof}
By the reflection-group theorem the groups $\Gamma_1,\Gamma_2$ have the presentations read off from the labelled
lattices, so $s_F\mapsto s_{\varphi(F)}$ extends to an isomorphism $\psi\colon\Gamma_1\to\Gamma_2$. Both are lattices
in $\operatorname{Isom}(\Hy)$, which has two components. The orientation-preserving subgroups $\Gamma_i^+$ are the
kernels of the characters sending every generating reflection to $-1$, so $\psi(\Gamma_1^+)=\Gamma_2^+$, and these are
lattices of finite covolume in the connected group $\operatorname{Isom}^+(\Hy)$. By finite-volume Mostow--Prasad rigidity \cite{mostow,prasad}, $\psi$ is conjugation by an isometry $g$ on
$\Gamma_1^+$. For a reflection $s\in\Gamma_1$, the element $\psi(s)^{-1}gsg^{-1}$ then centralizes $\Gamma_2^+$; such an isometry fixes the attracting fixed point of every loxodromic lattice element, hence fixes their closure, the whole sphere at infinity, pointwise, so it is the identity, and
$\psi$ is conjugation by $g$ on all of $\Gamma_1$.

Since $gs_Fg^{-1}=s_{\varphi(F)}$, the isometry $g$ carries the plane of each facet $F$ to the plane of $\varphi(F)$. So
$g(P_1)$ is an intersection of half-spaces bounded by the facet planes of $P_2$, with a facet in each of these
planes. Suppose one of the half-spaces, bounded by the plane $H$ of $\varphi(F)$, were the side of $H$ away from
$P_2$. Choose a facet $F'$ of $P_2$ not adjacent to $\varphi(F)$. In a polyhedron whose dihedral angles are at most
$\pi/2$ the planes of non-adjacent facets are disjoint, a theorem of Andreev \cite{andreev3}. (For finite-volume
polyhedra in $\Hy$ an open-access proof combines two facts: the closures in $\Hy$ of two faces of a non-obtuse
polyhedron meet exactly when their planes meet \cite[Lemma~4.4]{atkinson}; and, by the local argument of
\cite[Proposition~1.1(a)]{rhd}, a finite vertex lies on exactly three faces, which are pairwise adjacent, so
non-adjacent facets have disjoint closures in $\Hy$, and two facets meeting only at an ideal vertex have planes
that meet only at infinity.) So the plane of $F'$ lies on the side of $H$ that contains $P_2$, while $g(P_1)$ has
a facet in that plane on the other side, a contradiction. Hence $g(P_1)=P_2$, and $g$ induces $\varphi$.
\end{proof}
The hypothesis holds for every chiseled polyhedron, since cuts of the same source dimension are never adjacent (see
the proof of Theorem~\ref{thm:anglerule}). It fails for tetrahedra, whose facets are pairwise adjacent.

\paragraph{Dimension four.}
In dimension three a vertex on four facets is no obstruction: it becomes ideal, with a Euclidean
rectangular link. In dimension four an edge on four facets is excluded, because its transverse link is
spherical even when its endpoints are ideal. Both four-dimensional models of Section~\ref{sec:setting}
have such edges.
\begin{proposition}\label{prop:obstruction}
Moment $n=8$ and the chiseled $P(3,6)$ polytope admit no realization as a hyperbolic Coxeter $4$-polytope, even
with ideal vertices.
\end{proposition}
\begin{proof}
Each has an edge on four facets. At an interior point of that edge a
hyperbolic Coxeter realization would have a spherical quadrilateral as transverse link, with all angles at most
$\pi/2$. Its area, the angle sum minus $2\pi$, would be nonpositive, a contradiction. This is the two-dimensional
case of the fact that non-obtuse spherical polyhedra are simplices; the transverse link at an interior point of an
edge is spherical even if the edge's endpoints are ideal \cite[Theorem~8 and Corollary~12]{martelli}. Thus an edge
of a hyperbolic Coxeter $4$-polytope lies on exactly three facets. (Links at ideal vertices are Euclidean and need
not be simplices.)
\end{proof}

\paragraph{The five models.}
\begin{theorem}\label{thm:existence}
For each of the five three-dimensional models, there is a finite-volume hyperbolic Coxeter polyhedron with the
model's face lattice and the angles~\eqref{eq:rule}. Its four-facet vertices are ideal with rectangular cusps,
its trivalent vertices with three angles $\pi/3$ are ideal with triangular cusps, and its other vertices are
finite. The ideal/finite vertex counts are $48/24$, $72/48$, $72/48$, $80/48$ and $104/80$ for the hexagon,
moment, sphere, interior and $C(8,4)$ models.
\end{theorem}
\begin{proof}
Use outward unit spacelike normals $N_i=(n_i,t_i)$ with Lorentz matrix $J=\operatorname{diag}(1,1,1,-1)$. Impose
$N_i^tJN_i=1$, adjacent Gram values $0$ or $-1/2$, four-normal determinants zero at four-valent vertices, and six
gauge equations: with $n_F$ facets, $n_E$ edges and $n_4$ four-valent vertices, these are
$n_F+n_E+n_4+6=4n_F$ equations in $4n_F$ unknowns. For the resulting polynomial map $P$, a dyadic centre
$z_0$ and an approximate inverse $Y$, the certificate bounds
\[
 \delta\geq\|YP(z_0)\|_\infty,\qquad
 q\geq\sup_{z\in X}\|I-YDP(z)\|_\infty,
 \quad X=z_0+[-r,r]^{4n_F},\quad r=2^{-160},
\]
in exact rational interval arithmetic with endpoints in $2^{-384}\mathbb Z$, rounded outward, and checks
$q<1$ and $\delta+qr<r$. Then $z\mapsto z-YP(z)$ maps $X$ into itself as a contraction, and the contraction theorem
recalled in \cite[Section~9]{csp} gives it a unique fixed point in $X$. Since $q<1$, the matrix $YDP(z)$ is
invertible, so $Y$ is invertible, and the fixed point is an exact zero of $P$. Strict geometric margins certify the
intended incidences, convexity and finite volume throughout the box, and exact Gram identities, not intervals
containing zero, force the ideal vertices to be null; Appendix~\ref{app:certificates} gives this reduction. The vertex
counts are read from the labelled incidences.
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_hexagon.pdf}
\caption{The hexagon in its chiseled, integer all-affine and hyperbolic realizations, with the same labelled face
vector (72, 114, 44). Each Euclidean panel uses its own affine display map. The Klein-ball picture uses numerical
coordinates and shows the prescribed edge angles; it illustrates Theorem~\ref{thm:existence} and is not a further
certificate.}\label{fig:hex}
\end{figure}

\begin{proposition}\label{prop:andreev}
On the five models and the three planar configurations after Theorem~\ref{thm:anglerule}, the angle
rule~\eqref{eq:rule} satisfies conditions (m0)--(m5). The two definitions of prismatic circuit coincide there: there
are no prismatic 3-circuits, and $9,9,9,9,8,10,9,9$ prismatic 4-circuits. The six-angle quadrilateral test of the
compact theorem \cite{rhd} also holds, although it is not among Kolpakov's conditions.
\end{proposition}
This is an exact finite check, part of the certificates.

\paragraph{Exclusions.}
Compact Euclidean Coxeter polytopes are products of affine Coxeter simplices, hence simple. The seven types above
are non-simple, so they have no such realization. The five three-dimensional types also fail exact
finite-reflection-arrangement tests, including an exhaustive local check of the hexagon against $H_3$, and have no
all-right-angle hyperbolic realization: their $9,9,9,9,8$ prismatic 4-circuits (Proposition~\ref{prop:andreev})
would carry angle sum $2\pi$. The arrangement tests are exact computations not shipped with the paper.

\paragraph{The reflection groups.}
Steinberg's formula \cite{steinberg}, as stated in \cite{kp,yukita}, expresses the growth series of a Coxeter group
in its standard generators through its finite parabolic subgroups. For the reflection groups of
Theorem~\ref{thm:existence} these are generated by the empty set, single facets, adjacent pairs (of orders 2 and
3), and the triples at the finite vertices, all of type $(2,3,3)$. There are no others: two non-adjacent facets
satisfy no relation in the Coxeter presentation; three pairwise adjacent facets share a vertex, as there are no
prismatic 3-circuits, and at an ideal vertex their three angles $\pi/3$ give the infinite Euclidean triangle group;
and four facets would be pairwise adjacent with every three at a finite vertex, so their Coxeter diagram would be a
4-cycle with labels 3, of the infinite affine type $\tilde A_3$.

\begin{theorem}\label{thm:growth}
With $N(t)=(1+t)(1+t+t^2)(1+t+t^2+t^3)$ the five growth series are
\[
 W(t)=\frac{N(t)}{(1-t)(1-at-bt^2-ct^3-dt^4-et^5)},
\]
with the coefficients of Table~\ref{tab:groups}. Each growth rate is the largest root of
$x^5-ax^4-bx^3-cx^2-dx-e$, and none is a Salem or a Pisot number.
\end{theorem}
\begin{proof}
The series follow from Steinberg's formula and the finite parabolic subgroups above; they also follow from Yukita's
closed formula for non-compact Coxeter polyhedra with angles $\pi/2$ and $\pi/3$, in the numbers of facets and of
vertices of each type \cite[Section~3.2]{yukita16}. Each quintic is irreducible, with one real root between 42 and
128 and four roots of modulus below $1.2$. So no root is a root of unity, nothing cancels against $N$, and the poles
of $W$ are $t=1$ and the reciprocals of the roots of the quintic; the growth rate, the reciprocal of the radius of
convergence, is the largest root. It is a Perron number, as Yukita's theorem requires, and two further roots are
nonreal of modulus greater than one, so it is neither a Salem nor a Pisot number under any of the conventions of
the cited sources. These checks are part of the certificates (Appendix~\ref{app:certificates}).
\end{proof}
Parry's theorem that growth rates of cocompact Coxeter groups in dimensions two and three are Salem numbers
\cite{parry}, after Floyd and Cannon--Wagreich in the planar case \cite{floyd,cannon}, does not apply: these groups
are not cocompact.

\begin{table}[htbp]\centering\small
\begin{tabular}{lllll}\toprule
Model & $(a,b,c,d,e)$ & Growth rate & Covolume & $(2G_{ij})^2$ lies in\\\midrule
Hexagon & $(40,87,99,76,47)$ & $42.1222459$ & $81.8667020106$ & $(162,163)$\\
Moment $n=7$ & $(76,135,171,112,71)$ & $77.7645271$ & $145.0393534214$ & $(347,348)$\\
Sphere $n=7$ & $(76,135,171,112,71)$ & $77.7645271$ & $145.0393534214$ & $(347,348)$\\
Interior $n=7$ & $(84,143,187,120,79)$ & $85.6943777$ & $159.0157383496$ & $(14150,14151)$\\
$C(8,4)$ & $(126,197,269,158,103)$ & $127.5609677$ & $231.4360705156$ & $(11363,11364)$\\\bottomrule
\end{tabular}
\caption{The five reflection groups: growth-series coefficients, growth rates and covolumes (curvature $-1$),
and one certified non-integral cyclic product each. The growth rates and covolumes are rounded display
approximations; the certified covolume enclosures are those of Table~\ref{tab:volumes}.}\label{tab:groups}
\end{table}

\begin{theorem}\label{thm:covolume}
The covolume of each of the five groups lies in the interval $[c-6\cdot10^{-31},\,c+6\cdot10^{-31}]$
about the 30-place centre $c$ of Table~\ref{tab:volumes}; Table~\ref{tab:groups} rounds these centres
for display.
\end{theorem}
\begin{proof}
The chamber is cut into tetrahedra coned from one ideal vertex. After the hemisphere of a base face is normalized
to the unit hemisphere, its tetrahedron has volume $\iint_\Delta dx\,dy/(2(1-x^2-y^2))$ over the projected base
triangle $\Delta$, a formula obtained by integrating the volume form. It is evaluated in interval
arithmetic through the boundary expression of Appendix~\ref{app:certificates}, starting from the normal
boxes of Theorem~\ref{thm:existence}. The covolumes were first enclosed in ball arithmetic at a working
precision of 320 bits, which gave the printed centres. The verifier that accompanies the paper
recomputes every enclosure independently from the same normal boxes, in the outward-rounded arithmetic of
Theorem~\ref{thm:existence}, whose interval endpoints lie in $2^{-384}\mathbb Z$, and accepts only if
each recomputed enclosure lies strictly inside the interval of the theorem; the recomputed enclosures
and their outward-rounded endpoints are in Table~\ref{tab:volumes}. The moment and sphere models have
isomorphic incidence and angle data, so by Theorem~\ref{thm:rigidity} their chambers are isometric; their
covolumes were also enclosed separately and agree. As a numerical cross-check, quadrature from a different ideal
vertex agrees within $2.4\cdot10^{-48}$.
\end{proof}

Let $G$ be the Gram matrix of the unit outward normals. Vinberg's criterion \cite{vinberg67}, in the form of
\cite[Theorem~2.8]{bk}, with the description of the ground field of noncompact arithmetic groups in
\cite[Section~2]{bk}, implies that for a noncompact chamber of an arithmetic group every cyclic product of $2G$ is a
rational integer. Cyclic products run over all index sequences, so the length-two products $(2G_{ij})^2$ of
non-adjacent facets count.

\begin{theorem}\label{thm:nonarith}
None of the five reflection groups is arithmetic.
\end{theorem}
\begin{proof}
Every chamber has ideal vertices. For each, one length-two product is certified, by exact rational bounds from its
isolating box, to lie strictly between the consecutive integers of Table~\ref{tab:groups}. The criterion as recalled
then excludes arithmeticity.
\end{proof}

\paragraph{Billiards.}
Since each chamber is a fundamental domain for its reflection group, billiard trajectories that avoid
the edges unfold into geodesics in the reflection tiling of $\Hy$;
McMullen discusses this interpretation \cite{mcmullen}. No cluster-algebra identification is offered.

\paragraph{Formal checks.}
Parts of this section are also checked in the Lean~4 proof assistant (version~4.36) with Mathlib, with the inputs
named here. From the combinatorial data of the five models the kernel computes the vertex counts of
Theorem~\ref{thm:existence} and checks the bounds on $(2G_{ij})^2$ of Theorem~\ref{thm:nonarith}, with Vinberg's
criterion as a hypothesis. It checks conditions (m0)--(m5) on the five models, with the prismatic circuits enumerated
completely and Andreev's theorem as a hypothesis. Proposition~\ref{prop:obstruction} is derived from a certified
four-facet edge with the spherical area formula as an input (that the edge belongs to each face lattice is read off
outside the formal statement). The rigidity argument of Theorem~\ref{thm:rigidity} is checked in the Lorentz model,
with the Coxeter presentation, Mostow--Prasad rigidity and the disjointness of non-adjacent facet planes as inputs.
No formal statement yet ties a model's data to an actual chamber in $\Hy$, so none of these results is formalized in
full.

\section{Computations and data}\label{sec:data}
The \texttt{certificates/} directory accompanies the paper. It holds the labelled models, the normal
boxes, the volume inputs (ideal apex, tetrahedron count and enclosure interval), the growth and
arithmeticity data, a standard-library verifier with its replay command, and deliberately corrupted
controls that the verifier must reject. The verifier checks the finite content of
Theorems~\ref{thm:existence}, \ref{thm:growth}, \ref{thm:covolume} and~\ref{thm:nonarith}, the three planar
instances after Theorem~\ref{thm:anglerule}, and Proposition~\ref{prop:andreev} (Appendix~\ref{app:certificates}).
The Klein-ball display of Figure~\ref{fig:hex} is numerical. The censuses and the alternative angle
assignments of Section~\ref{sec:open}, and the reflection-arrangement tests, are exact computations, from complete enumerations of regular subdivisions in
rational arithmetic, reported here without shipped data or checker; passing the screens is not a convex realization.

\section{Beyond the setting: outlines and open questions}\label{sec:open}
The results of this section go beyond zero excess or general position. The propositions marked
\emph{outline only} are stated with outlines of their arguments; the step that each leaves unwritten
is named in its outline.
\paragraph{Beyond zero excess.}
Here the readings differ. On exact censuses of 140 configurations with positive excess (89, 37 and 14 of coranks
three, four and five), V, D2 and D3 fail the exact screens for the face lattice of a $d$-polytope (gradedness, the
lattice property, Eulerian intervals and the homology of a sphere) on every configuration, while F passes them on
82, 19 and 3; so F is the reading to study. Let $s(S)$ be the largest
dimension of a dependency space shared by two cells of $S$, and $\eta(S)$ the dimension of the space of relations
among the $\Lambda(C)$ that are not generated by these shared dependencies. On all 121 of these configurations in
which two cells of some regular subdivision share a dependency, the F order passes the screens exactly when every
regular subdivision has $\eta(S)=0$ and $s(S)\le1$. This is an observation on a finite census.

It is not a criterion in general. The eight points $(0,0,0)$, $(0,0,6)$, $(6,0,3)$, $(0,10,5)$, $(-14,-14,-1)$,
$(2,0,1)$, $(0,4,2)$ and $(-6,-6,3)$ in $\R^3$, of corank four, have $\eta(S)=0$ and $s(S)\le1$ on all 237 regular
subdivisions, yet their F order contains six nested families with five strict inclusions among nonempty families,
more than the face lattice of a $4$-polytope allows. Let $N(S)$ be the number of cells of $S$ with a nonzero
dependency space, and $q(S)$ the number of connected components of the graph on these cells that joins two of them
when they share a dependency.

\begin{proposition}[outline only]\label{prop:necessity}
In every corank, $e(S)\ge N(S)-q(S)$, strictly when $s(S)\ge2$ or $\eta(S)>0$. If the F order of $A$ passes every
screen, then $e(S)=N(S)-q(S)$ on every regular subdivision $S$; in particular $\eta(S)=0$ and $s(S)\le1$.
\end{proposition}
\begin{proof}[Outline]
For each edge of a spanning forest of the graph choose a shared dependency $\lambda$ of its two cells $C,C'$; the
vector with $\lambda$ at $C$ and $-\lambda$ at $C'$ lies in the kernel of the sum map. These $N(S)-q(S)$ kernel
vectors are independent (remove a leaf of the forest), so $e(S)\ge N(S)-q(S)$. A second independent shared vector
on one edge, or a relation outside their span, adds one more, which gives the strict cases. For the second
statement, refine the cells of $S$ to the triangulations induced by one generic height and insert local face flags
in reverse order; this gives an F chain of $d+e(S)-N(S)+q(S)$ strict inclusions among nonempty families. We do not
write out the verification that each member of this chain is an F family.
\end{proof}
In the eight-point counterexample one subdivision has three such cells, sharing dependencies pairwise, so
$e(S)=3>N(S)-q(S)=2$. On 64 further configurations chosen in advance (of coranks four and five), F passes exactly
when $e(S)=N(S)-q(S)$ on every regular subdivision; this too is an observation.

\begin{proposition}[outline only]\label{prop:sufficiency}
In every corank, the F order of $A$ passes the screens exactly when $e(S)=N(S)-q(S)$ on every regular
subdivision $S$. It is then a graded lattice whose proper part is the face poset of a regular cell decomposition
of the $(d-1)$-sphere, every interval being a PL sphere. For $d=3$ it is the face lattice of a $3$-polytope.
\end{proposition}
\begin{proof}[Outline]
Necessity is Proposition~\ref{prop:necessity}. Under the condition, at every regular subdivision each shared
dependency space is a line, and the cells with a dependency together with these lines form a forest; the condition
passes to every full-dimensional subset of the configuration; and the refinements inside the cells of a first cut
can be scheduled compatibly along the forest and glued to regular subdivisions of the whole configuration, so that
every F family is the union of a chain of regular subdivisions. The families below a given one then correspond to
the faces of a pointed order cone, which gives the sphere structure. For $d=3$, Steinitz's theorem applies. The
compatible scheduling and gluing step is the part not written out here. For $d\ge4$ no convex realization is
given (see the open questions below).
\end{proof}

\paragraph{Beyond general position.}
For $k+4$ points the polytope premise can be replaced by a finite test.

\begin{proposition}[outline only]\label{prop:beyondgp}
Let $A$ be $k+4$ points with rational coordinates spanning $\R^k$, $k\ge2$, in any position. Its recursive-family
poset is the face poset of a $3$-polytope exactly when every regular subdivision of $A$ has zero excess, that is,
when $A$ satisfies $T_3$. The angle rule then gives a finite-volume hyperbolic Coxeter realization, unique up to
isometry.
\end{proposition}
\begin{proof}[Outline]
Necessity is Proposition~\ref{prop:readings}(b). For sufficiency, under $T_3$ each proper regular subdivision has
no cell with a dependency, one cell of corank one or two, or two cells of corank one (a marked square). The step not
written out here is that every family is recovered as the union of the regular subdivisions it contains. Granting
it, the poset is the flag truncation of the secondary polytope with the edges at each marked square contracted, as
above; the four readings agree on it by Proposition~\ref{prop:readings}(a), and the proof of
Theorem~\ref{thm:anglerule} applies.
\end{proof}
An exact census of 232 configurations agrees: 128 of six points in the plane, and 64, 32 and 8 in dimensions three to
five. The 143 with zero excess have $3$-polytope posets, each with a certified hyperbolic realization by the angle
rule, in 18 combinatorial types; the other 89 fail the first screen, gradedness. Whether the poset is a polytope
depends on the coordinates, not only on the order type, even in general position: the six points $(0,0)$, $(0,4)$,
$(4,0)$, $(1,1)$, $(1,2)$, $(2,1)$ have positive excess and a poset that is not a $3$-polytope, while $(0,2)$,
$(1,3)$, $(2,7)$, $(2,8)$, $(4,5)$, $(7,3)$, of the same order type, have zero excess.

\paragraph{The face-to-face reading beyond zero excess.}
In the face-to-face reading the polytope survives beyond zero excess. Call a $2$-face of the secondary polytope a
\emph{marked square} when the cells of its subdivision that carry a dependency all have corank one and carry exactly
two distinct dependency lines; under zero excess this is the notion above.

\begin{proposition}[outline only]\label{prop:beyondzero}
Let $A$ be $k+4$ points spanning $\R^k$, in any position, with $e(S)=N(S)-q(S)$ on every regular subdivision $S$.
Then the F order of $A$ is the flag truncation of the secondary polytope with the edge labelled $(v,f)$ contracted
for every marked square $f$ and every vertex $v$ of $f$, and it is the face lattice of a $3$-polytope. By
Proposition~\ref{prop:necessity} the condition is also necessary.
\end{proposition}
\begin{proof}[Outline]
The contracted edges form a matching, and the contracted complex is a polyhedral map on the $2$-sphere, so
Steinitz's theorem applies. The identification of the F order with this complex rests on the gluing step of
Proposition~\ref{prop:sufficiency}, which is not written out here.
\end{proof}
Exact computations agree on the 616 six-point configurations of the open questions below; on each of the 576 that
satisfy the condition, the F order has $4f_1-4M$ vertices, $6f_1-4M$ edges and $f_0+f_1+f_2$ facets, with
$(f_0,f_1,f_2)$ the secondary polytope's face numbers and $M$ its number of marked squares.

\paragraph{Open questions.}
Which other angle assignments are realizable? Does the angle rule extend to configurations with positive excess
whose F order is still a $3$-polytope? What do the growth rates and covolumes of these non-arithmetic groups say about
the billiards?

For the first, a search of three families of alternative labels (by local edge type, on at most two symmetry
orbits, and on at most two edges) on the eight models finds 171,055 realizable assignments, all non-arithmetic,
with 6,073 distinct growth rates, 2,862 of them Pisot numbers and none a Salem number; the angle rule is neither the
only realizable assignment nor extremal among them. For the second there is finite evidence: among 616
configurations of six points in the plane with three on a line, the F order is a $3$-polytope on 576 (384 of them
with positive excess, in 11 combinatorial types), exactly those with $e(S)=N(S)-q(S)$ on every regular subdivision,
and on every one of them the angle rule passes with a certified realization.

On the combinatorial side, Proposition~\ref{prop:sufficiency} describes the F order under $e(S)=N(S)-q(S)$ as a
regular cell decomposition of a sphere. For $d\ge4$ it is open whether that order is then the face lattice of a
convex $d$-polytope.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and
other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude
Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other, with machine-checked Lean~4/Mathlib components where noted. The
author designed and directed the research program. \par The finite certificates of
Appendix~\ref{app:certificates} ship with the paper and run with the Python standard library. The results marked
\emph{outline only} are stated with outlines of their arguments; complete written arguments are not included here.
\par The decision to circulate this document is the author's; the mathematics itself awaits external verification.
Accordingly, the results are offered as \emph{proof candidates pending external review}, and no claim in this
document should be treated as established until that review has occurred.

\appendix
\section{Finite certificates and their verification}\label{app:certificates}

The \texttt{certificates/} directory contains eight labelled models and a
verifier that needs only the Python standard library:
\texttt{python3 -B verify\_certificates.py all} recomputes the checks below,
and \texttt{controls} runs deliberately corrupted examples. The data are
facet--vertex incidences, rational normal boxes, six gauges per model,
vertex-solving triples, and declared growth polynomials, root disks, cyclic
products and volume intervals. No declared verdict or approximate residual is
accepted as a certificate.

\paragraph{Replay and corrupted controls.}
In the \texttt{certificates/} directory, with Python 3.10 or later, the command
\texttt{python3 -B verify\_certificates.py all} checks the eight models and
prints one record per model, including the recomputed rational volume
enclosure; it exits with a nonzero status on any rejection. The command
\texttt{python3 -B verify\_certificates.py controls} first runs positive
controls (the regular ideal tetrahedron and octahedron), then plants defects
and requires each to be rejected for the intended reason: a normal box whose
first centre coordinate is displaced by $2^{-10}$ fails the contraction
inclusion; a volume interval translated by $10^{-9}$ fails containment of the
recomputed enclosure, and one with its lower end moved inward by $10^{-9}$ is
reversed; a displaced Rouch\'e disk, a wrong facet count in the growth data, a
shifted Gram interval, and right angles on any prismatic four-circuit are each
rejected. In \texttt{models.json.gz} the normal boxes are the field
\texttt{box} of each model (rational centres, gauges and the radius exponent
$-160$), and the volume inputs are the field \texttt{volume} (apex, tetrahedron
count, centre and interval).

\paragraph{Coverage and mathematical dependencies.}
The checks support the existence and vertex counts of
Theorem~\ref{thm:existence}, the growth series of Theorem~\ref{thm:growth},
the volume enclosures of Theorem~\ref{thm:covolume}, the cyclic-product
bounds of Theorem~\ref{thm:nonarith}, the three planar existence instances
after Theorem~\ref{thm:anglerule}, and the Andreev checks of
Proposition~\ref{prop:andreev}. They also reconstruct all Gram entries from
the boxes; this concerns enclosures of exact realizations. The general statement
of Theorem~\ref{thm:anglerule}, the rigidity argument of
Theorem~\ref{thm:rigidity}, the reflection-group theorem and the recalled
criteria are mathematical inputs, not conclusions of a finite enumeration.

\paragraph{Outward rules and existence.}
Arithmetic intervals have endpoints in $2^{-384}\mathbb Z$; addition and
subtraction are exact, while products, quotients and integer square roots
round outward. Every inclusion decision is thus an integer inequality. A
floating elimination proposes an inverse $Y$ with exact dyadic entries; only
the recomputed bounds $\|I-YDP(X)\|_\infty\leq q<1$ and
$\|YP(z_0)\|_\infty+qr<r$ authorize acceptance.

The supplied boxes have radius $r=2^{-160}$ and use the polynomial
constraints of the proof of Theorem~\ref{thm:existence}. Their rational centres
come from the computation at 320 bits of working precision that first enclosed
the covolumes; acceptance does not depend on how they were found, only on the
bounds recomputed on the grid $2^{-384}\mathbb Z$. A different inverse
proposal is harmless if the strict bounds pass. The verifier reconstructs every edge and vertex type, checks
strict nonincident slacks, independent vertex-solving planes, distinct
vertices, noncollinear facet vertices, and positive spanning normals.
Incidence identities and ideal nullity follow from the polynomial equations
and the algebraic arguments below, rather than from intervals containing zero.

At a trivalent ideal vertex the Gram matrix has diagonal $1$ and off-diagonal
$-1/2$. The sum of its three normals is a nonzero null vector, since its time
coordinate is positive. It spans the common orthogonal line. At a four-valent
vertex, the determinant equation and an independent solving triple give a
three-dimensional span of normals. Consecutive normals are orthogonal.
Write $a,b<0$ for the opposite Gram entries. The determinant of their Gram
matrix is $(1-a^2)(1-b^2)$, so at least one opposite pair has product $-1$.
The sum of that pair is a nonzero null vector orthogonal to all four normals.
Their common vertex is therefore null. In the positive definite quotient of
its orthogonal space by that null line, the two opposite unit normals in each
pair are antipodal; hence both opposite products equal $-1$.

The listed feasible vertices are extreme points by their independent solving
planes. Each listed facet is a genuine supporting polygon by strict slacks
and noncollinearity. Every edge has exactly two listed facets, every vertex
link is a cycle, and the boundary is connected with Euler characteristic two.
These supporting polygons therefore comprise the boundary of their convex
hull. Positive spanning normals make the half-space intersection bounded in
the Klein affine chart. This supplies the geometric reduction from the
checked inequalities to the intended polyhedron.

\paragraph{Volumes.}
Choose the declared ideal apex and project each facet not containing it to
its normalized hemisphere. Internal edges of a fan triangulation cancel, so
the verifier sums the boundary flux directly around each convex projected
polygon. It checks the orientation and positive contribution of each such
polygon. The equivalent tetrahedron counts are $127,221,227,243,347$.
For an oriented side from $p$ to $q$, put
\[
 u=\frac{q-p}{\|q-p\|},\qquad h=\det(u,p),\qquad
 d=|h|,\qquad \alpha=\arccos d,\qquad
 \theta_p=\arctan\frac{p\cdot u}{d}.
\]
Its contribution is
\[
 \frac{\operatorname{sign}(h)}4\bigl(H(\theta_q)-H(\theta_p)\bigr),
 \quad
 H(\theta)=-\Lambda(\alpha+\theta)+\Lambda(\alpha-\theta)
                         +2\Lambda(\pi/2+\theta).
\]
Here $\Lambda(x)=-\int_0^x\log|2\sin s|\,ds$.
An ideal endpoint has $\theta=\pm\alpha$ exactly, so the zero argument is
eliminated algebraically. If the interval for $h$ contains zero, the entire
chord has absolute flux at most $2\sup|h|$, checked only for
$\sup|h|<1/2$. Indeed, with $\beta=\arcsin d$, the full-chord flux is
$\Lambda(\beta)-\Lambda(2\beta)/2$, whose derivative is
$\log(2\cos\beta)$; integration bounds it by $\beta\log2<2d$.
A subsegment has no greater absolute flux.

For completeness, the integral formula follows from
$\int_{\sqrt{1-x^2-y^2}}^\infty z^{-3}\,dz
=1/(2(1-x^2-y^2))$ and the planar vector field
$-\log(1-r^2)(x,y)/(4r^2)$. Its divergence is that integrand, and
$H'(\theta)=\log(1-d^2\sec^2\theta)$ gives the boundary expression.
At ideal endpoints it is understood by an integrable logarithmic limit.
This derivation is part of the written argument, not of the finite check.

No numerical quadrature is used for acceptance. Machin's identity supplies
$\pi$ from alternating arctangent series. The logarithm uses
$\log x=2\sum_{j\geq0}z^{2j+1}/(2j+1)$ with
$z=(x-1)/(x+1)$ after scaling by a power of two.
Periodicity and oddness reduce the Lobachevsky evaluation to
\[
 \Lambda(x)=x(1-\log(2x))+
 \sum_{n=1}^{110}\frac{(-1)^{n+1}2^{2n-1}B_{2n}}
                         {n(2n)!(2n+1)}x^{2n+1}+R_{110}(x).
\]
The rational Bernoulli coefficients follow from their defining recurrence.
This is the integrated logarithmic sine series
\cite[Eq.~4.19.7]{dlmf-certificates}.
For $x>0$ and $\rho=(x/\pi)^2<3/10$, the remainder satisfies
\[
 0<R_{110}(x)\leq
 \frac{2x\rho^{111}}{111\cdot223(1-\rho)}.
\]
This follows from $\zeta(2n)<2$ and the geometric tail. An interval crossing
zero uses $|\Lambda(x)|\leq e(1-\log(2e))+e^3$ for $|x|\leq e<1/4$.
The resulting enclosures lie strictly within the printed values plus or minus
$6\cdot10^{-31}$. Table~\ref{tab:volumes} gives, for each model, the ideal apex
(a zero-based vertex label of the shipped model), the equivalent number of
tetrahedra, the 30-place centre $c$ of Theorem~\ref{thm:covolume}, and the
enclosure recomputed by the verifier, with its endpoints rounded outward to 36
places. Each recomputed enclosure has width below $2\cdot10^{-40}$ and lies at
distance more than $10^{-31}$ from both ends of $[c-6\cdot10^{-31},c+6\cdot10^{-31}]$.
The moment and sphere models, computed from different apexes and boxes, give
enclosures that agree to the printed places. These centres were first obtained
in ball arithmetic at 320 bits of working precision, from the same boxes;
the enclosures of Table~\ref{tab:volumes} are those of the shipped verifier,
whose interval endpoints lie in $2^{-384}\mathbb Z$. That grid is only the
rounding grid of the arithmetic: it is much finer than the box radius
$2^{-160}\approx6.8\cdot10^{-49}$, which is in turn far below the stated
tolerance $6\cdot10^{-31}$. The short decimals of Table~\ref{tab:groups} are display
approximations of the centres.

\begin{table}[htbp]\centering\small
\begin{tabular}{llll}\toprule
Model & Apex & Tetrahedra & Centre $c$; recomputed enclosure, rounded outward\\\midrule
Hexagon & 2 & 127 & $\mathtt{81.866702010606457764303775533738}$\\
 & & & $\mathtt{[81.866702010606457764303775533738244385,}$\\
 & & & $\mathtt{\phantom{[}81.866702010606457764303775533738244386]}$\\[2pt]
Moment $n=7$ & 1 & 221 & $\mathtt{145.039353421396973270672841680102}$\\
 & & & $\mathtt{[145.039353421396973270672841680101576093,}$\\
 & & & $\mathtt{\phantom{[}145.039353421396973270672841680101576094]}$\\[2pt]
Sphere $n=7$ & 0 & 227 & $\mathtt{145.039353421396973270672841680102}$\\
 & & & $\mathtt{[145.039353421396973270672841680101576093,}$\\
 & & & $\mathtt{\phantom{[}145.039353421396973270672841680101576094]}$\\[2pt]
Interior $n=7$ & 0 & 243 & $\mathtt{159.015738349617364348081367686096}$\\
 & & & $\mathtt{[159.015738349617364348081367686096029650,}$\\
 & & & $\mathtt{\phantom{[}159.015738349617364348081367686096029651]}$\\[2pt]
$C(8,4)$ & 6 & 347 & $\mathtt{231.436070515585680237631311966751}$\\
 & & & $\mathtt{[231.436070515585680237631311966751101651,}$\\
 & & & $\mathtt{\phantom{[}231.436070515585680237631311966751101652]}$\\\bottomrule
\end{tabular}
\caption{Covolume enclosures (curvature $-1$). By Theorem~\ref{thm:covolume} each
covolume lies in $[c-6\cdot10^{-31},c+6\cdot10^{-31}]$; the verifier's own
enclosure, rounded outward to 36 places, is the bracketed interval. The file
\texttt{certificates/VOLUMES.md} repeats these values.}\label{tab:volumes}
\end{table}

The regular ideal tetrahedron and octahedron provide positive
controls with volumes $3\Lambda(\pi/3)$ and $8\Lambda(\pi/4)$.
An explicit permutation of the $80$ facets and $120$ vertices of the moment
and sphere models is checked to preserve every incidence and edge angle.
Together with Theorem~\ref{thm:rigidity}, this gives their exact
volume equality; overlap of numerical intervals alone would not give equality.

\paragraph{Growth, arithmeticity and Andreev checks.}
Every finite parabolic subset is reconstructed from the labelled adjacency
graph. There are no four-cliques; the finite triples are exactly the
$(2,3,3)$ vertices. The verifier compares the expanded Steinberg identity with
the declared numerator and denominator. The quintics are irreducible modulo
$5,5,5,5,7$, respectively: it checks
$x^{p^5}\equiv x\pmod f$ and $\gcd(f,x^p-x)=1$ over the indicated prime field.
Five disjoint rational complex disks each contain one root by the strict
Rouch\'e inequality
\[
 |f(c)|+\sum_{k=2}^{5}\left|\frac{f^{(k)}(c)}{k!}\right|r^k
 <|f'(c)|r.
\]
Exactly three disks lie outside the unit circle and two inside; the two
outside disks other than the real growth root are nonreal. All four other
roots have modulus below $1.2$. This verifies the exclusions of Salem and
Pisot types and rules out cancellation with the numerator.

For arithmeticity, the verifier recomputes each declared Gram interval from
the same normal box and checks that $4G_{ij}^2$ lies strictly between the
stated consecutive integers. Each model has ideal vertices. The
non-arithmeticity conclusion is the specialization of the noncompact
Vinberg criterion recalled before Theorem~\ref{thm:nonarith}.

For Andreev's conditions all angles are exact fractions of $\pi$. Both
prismatic-circuit definitions are enumerated and compared. Their counts are
$0$ for length three and $9,9,9,9,8,10,9,9$ for length four. The ideal-vertex
path clause has no instance; none of the eight models is a triangular prism.
The supplementary six-angle quadrilateral test also passes. These checks
concern these eight models only.

\end{document}